\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Ap}{\operatorname{Ap}}
\newcommand{\Max}{\operatorname{Max}}
\newcommand{\PC}{\operatorname{PC}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\pos}[1]{(#1)_{+}}
\newcommand{\gr}[2]{{#1}^{\langle #2\rangle}}

\title{A path certificate for Wilf's conjecture\\and verification up to multiplicity 38}
\author{Jason Collier}
\hypersetup{pdftitle={A path certificate for Wilf's conjecture and verification up to multiplicity 38},
  pdfauthor={Jason Collier}}
\date{28 December 2026\\Version 3}

\begin{document}
\maketitle

\begin{abstract}
We prove Wilf's conjecture for every numerical semigroup of multiplicity
at most $38$, with no restriction on genus or conductor. The Wilf number
is bounded below by a weighted longest-path certificate on the finite
downset of Ap\'ery normal forms, uniformly in the heights of the
generators, and a carry estimate turns this into a criterion that depends
only on the downset. Using Macaulay's theorem on Hilbert functions, we
bound that criterion from below by an integer depending only on the
number of normal forms of each degree. This Hilbert-shadow bound settles
entire pairs of multiplicity and embedding dimension without enumerating
labelled downsets. In the range where we apply it, it fails for only
four degree sequences, which we treat with further shadow estimates, a
packing argument and a finite search. Exhaustive enumerations of labelled downsets treat the
smaller embedding dimensions. For $25\le m\le29$ and embedding dimension
$4$, $5$ or $6$ they give $W\ge20$, and this bound is attained.
\end{abstract}

\section{Introduction}

A numerical semigroup is a submonoid $S\subseteq\N=\{0,1,2,\ldots\}$
with finite complement. For $S\ne\N$ write $m$ for its multiplicity, $e$
for the cardinality of its minimal generating set (the embedding
dimension) and $c$ for its conductor, and put $n=|S\cap[0,c)|$. Wilf's
conjecture \cite{Wilf} asserts that
\begin{equation}\label{eq:wilf}
 W(S):=en-c\ge0 .
\end{equation}
It holds for $e\le3$ \cite{FGH,DM}, for $c\le3m$ \cite{EliahouMacaulay}
and for $3e\ge m$ \cite{EliahouGraph}. Bruns, Garc\'ia-S\'anchez,
O'Neill and Wilburne verified it for $m\le18$ with a polyhedral algorithm
\cite{BGOW}, and Kliem and Stump extended this to $m=19$ \cite{KS}.
Delgado, Eliahou and Fromentin verified it for all semigroups of genus at
most $100$ \cite{DEF}; see \cite{Delgado} for a survey. A recent preprint
of Svoray \cite{Svoray} shows that only finitely many semigroups with
$4\le e<m$ can violate the conjecture and treats embedding dimension
four; it is not used here.

\begin{theorem}[Computer-assisted]\label{thm:main}
Every numerical semigroup of multiplicity $m\le38$ satisfies Wilf's
conjecture.
\end{theorem}

\begin{theorem}[Computer-assisted]\label{thm:twenty}
Every numerical semigroup with $25\le m\le29$ and $e\in\{4,5,6\}$
satisfies $W(S)\ge20$. The bound is attained by
$\langle25,26,29,32,33\rangle$.
\end{theorem}

This paper supersedes the author's earlier preprint for $m\le24$
\cite{Collier24}, whose census we recompute in Table~\ref{tab:census}.

\paragraph{Method.}
Write $S=\langle m,g_1,\dots,g_d\rangle$ with $e=d+1$. The Ap\'ery normal
forms of $S$ form a downset $B\subseteq\N^d$ of $m$ exponent vectors on
which the residues of the generators induce a bijection onto $\Z/m\Z$
(Section~\ref{sec:tiles}). From this finite labelled downset we compute a
path certificate $\PC$ with $W(S)\ge\PC$ for every choice of the
generator heights (Section~\ref{sec:path}). A carry estimate gives
$\PC\ge R_0(B)-D(B)$, where $R_0$ and $D$ depend only on the shape of $B$
(Section~\ref{sec:shape}). The new ingredient is the bound
\[
R_0(B)-D(B)\ge L(H),
\]
where $H=(H_0,H_1,\dots)$ counts the elements of $B$ of each total
degree (Section~\ref{sec:shadow}). Its proof combines Macaulay's theorem
on the growth of Hilbert functions with a weighted count of the edges
between consecutive degrees, and uses no property of the labels. The
sequences $H$ that can occur are constrained by Macaulay's theorem and
are few: the $63$ pairs $(m,e)$ treated this way have $266{,}873$
candidate sequences in total, whereas a single row of labelled downsets
can contain more than $10^7$ representatives. Only four of these sequences have $L(H)<0$;
for them we use further shadow estimates, an additive packing argument
and, in one subcase, a finite search (Section~\ref{sec:exceptions}).
After applying the published results for $m\le19$, $e\le3$ and
$3e\ge m$, the remaining pairs outside the profile calculation have
$20\le m\le24$, or $25\le m\le29$ with $4\le e\le6$, or
$30\le m\le38$ with $4\le e\le5$. We enumerate labelled downsets
for these pairs in Section~\ref{sec:enumeration}.

Table~\ref{tab:coverage} shows which argument covers each pair $(m,e)$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{lll}
\toprule
Multiplicity & Embedding dimension & Argument\\
\midrule
$m\le19$ & all & \cite{BGOW} ($m\le18$), \cite{KS} ($m=19$)\\
all & $e\le3$ & \cite{FGH,DM}\\
all & $3e\ge m$ & \cite{EliahouGraph}\\
\midrule
$20\le m\le24$ & $4\le e$, $3e<m$ & shape certificate on all tiles, one exception (Table~\ref{tab:census})\\
$25\le m\le29$ & $4\le e\le6$ & path certificate on all tiles (Table~\ref{tab:ext})\\
$25\le m\le29$ & $7\le e$, $3e<m$ & Hilbert-shadow bound (Table~\ref{tab:profiles})\\
$30\le m\le38$ & $e=4$ & path certificate on all tiles (Table~\ref{tab:low})\\
$30\le m\le38$ & $e=5$ & shape certificate on all tiles (Table~\ref{tab:low})\\
$30\le m\le38$ & $6\le e$, $3e<m$ & Hilbert-shadow bound (Table~\ref{tab:profiles}),\\
 & & four profiles with $e=6$ by Section~\ref{sec:exceptions}\\
\bottomrule
\end{tabular}
\caption{Coverage of Theorem~\ref{thm:main}. The condition $3e<m$ means
$e\le\lfloor(m-1)/3\rfloor$; pairs with $3e=m$ belong to the third
line.}\label{tab:coverage}
\end{table}

\paragraph{Three kinds of minimum.}
The paper reports three different minima, which should not be confused.
A value of $L(H)$ is a lower bound for $R_0-D$ over \emph{all} downsets
with degree sequence $H$, labelled or not; its minimum over sequences is
a property of the bound, and no downset need attain it. The minima of
$\PC$ and of $R_0-D$ in Tables~\ref{tab:census}--\ref{tab:low} are
attained by labelled tiles, which need not arise from semigroups.
In Theorem~\ref{thm:twenty} an explicit semigroup attains the
uniform lower bound for $W$.

\paragraph{Relation to earlier uses of Macaulay's theorem.}
Eliahou \cite{EliahouMacaulay} used Macaulay's theorem to bound
the growth of sumsets in the proof for $c\le3m$. Here the graded
algebra is the quotient by the monomial ideal of exponent vectors
outside the Ap\'ery downset $B$. Its Hilbert function counts the
normal forms of each degree. Applying the same growth theorem to
the downclosure of each level of $B$ lets us bound the number of
lower-degree cells that extend to that level. Finite divisor-closed sets of
monomials modelling Ap\'ery sets also underlie Eliahou's divsets
\cite{EliahouDivsets}, where they are studied through matchings in an
associated graph. We are not aware of an earlier use of Macaulay's bound
on these degree counts to estimate the Wilf number.

\section{Ap\'ery normal forms and cyclic tiles}\label{sec:tiles}

Let
\[
S=\langle m,g_1,\ldots,g_d\rangle,\qquad e=d+1,
\]
be a minimal generating set. Each $g_j>m$ has the form
$g_j=a_j+mh_j$ with $1\le a_j<m$ and integer $h_j\ge1$. The $a_j$ are
distinct, since two generators in the same residue class would make the
larger one decomposable, and $\gcd(m,a_1,\ldots,a_d)=1$.

The Ap\'ery set $\Ap(S,m)=\{s\in S:s-m\notin S\}$ contains one element
in each residue class modulo $m$. For each of its elements, select the
lexicographically least factorization over $g_1,\ldots,g_d$; one exists,
because a factorization of $s\in\Ap(S,m)$ over $m,g_1,\dots,g_d$ cannot
use $m$. Let
$B\subseteq\N^d$ be the set of selected exponent vectors, and put
$w(b)=\sum_jg_jb_j$. Write $b\le z$ for the coordinatewise order,
$|b|=\sum_jb_j$, and $\mathbf e_1,\dots,\mathbf e_d$ for the unit
vectors.

\begin{lemma}\label{lem:normal}
The set $B$ is a downset of cardinality $m$, contains the origin and all
unit vectors, and the map $\phi(b)=\sum_ja_jb_j\pmod m$ is bijective on
$B$.
\end{lemma}
\begin{proof}
If $b\in B$ and $v\le b$, then $w(v)\in\Ap(S,m)$: otherwise
$w(b)-m=(w(v)-m)+w(b-v)$ would belong to $S$. If a factorization of
$w(v)$ were lexicographically smaller than $v$, adding $b-v$ would give a
smaller factorization of $w(b)$. Thus $v\in B$. Each $g_j$ lies in
$\Ap(S,m)$, since otherwise $g_j=m+(g_j-m)$ would be decomposable, and
by minimality $\mathbf e_j$ is its only factorization over
$g_1,\ldots,g_d$. Hence $B$ contains the unit vectors, and the origin,
the factorization of $0$. Distinct elements of $\Ap(S,m)$ have distinct
selected factorizations, so $|B|=m$. Finally $w(b)\equiv\phi(b)\pmod m$,
and $w$ maps $B$ onto $\Ap(S,m)$, which meets every residue class modulo
$m$ exactly once.
\end{proof}

\begin{definition}
A \emph{nondegenerate downset} of size $m$ in $\N^d$ is a downset
$B\subseteq\N^d$ with $|B|=m$ containing the origin and all unit vectors.
A \emph{nondegenerate cyclic tile} is such a downset together with labels
$a\in\{1,\ldots,m-1\}^d$ for which $\phi(b)=a\cdot b\pmod m$ is
bijective on $B$.
\end{definition}

The verification includes every nondegenerate cyclic tile, whether or
not it arises from a numerical semigroup; by Lemma~\ref{lem:normal} this
larger class suffices. Define the endpoint weight
\begin{equation}\label{eq:mu}
\mu(b)=\sum_{j:\,b+\mathbf e_j\notin B}(b_j+1)\qquad(b\in B).
\end{equation}
Thus $\mu\ge0$, and $\mu(0)=0$ for a nondegenerate downset.

\begin{lemma}[Discrete summation]\label{lem:summation}
For every function $f:B\to\mathbb R$,
\begin{equation}\label{eq:summation}
\sum_{b\in B}\mu(b)f(b)
=d\sum_{b\in B}f(b)
+\sum_{b\in B}\sum_{j:b_j>0}b_j\bigl(f(b)-f(b-\mathbf e_j)\bigr).
\end{equation}
Consequently
\begin{equation}\label{eq:moments}
\sum_b\mu(b)=dm,\qquad
\sum_b\mu(b)b_j=(d+1)\sum_bb_j\quad(1\le j\le d).
\end{equation}
\end{lemma}
\begin{proof}
Expand the left side of \eqref{eq:summation} as
\[
\sum_b(|b|+d)f(b)
-\sum_{\substack{b,j\\b+\mathbf e_j\in B}}(b_j+1)f(b).
\]
In the second sum substitute $v=b+\mathbf e_j$. The downset property
identifies the indexing set with all pairs $(v,j)$ with $v\in B$ and
$v_j>0$. This gives \eqref{eq:summation}. Apply it to $f=1$ and
$f(b)=b_j$.
\end{proof}

\section{The path certificate}\label{sec:path}

For a cyclic tile put $A(b)=a\cdot b$. For a target
$t\in\{0,\ldots,m-1\}$ set
\begin{align}
l_t&=m-1-t,& N_t(b)&=\left\lfloor\frac{A(b)+l_t}{m}\right\rfloor,
\label{eq:carry}\\
\Psi_t(b)&=|b|+N_t(b),&
E_t(b)&=\max_{z\in B,\,z\ge b}\bigl(\Psi_t(z)-\Psi_t(b)\bigr).
\label{eq:path}
\end{align}
The maximum in \eqref{eq:path} is attained at a coordinatewise maximal
cell, since $\Psi_t$ increases strictly along each upward unit step.
Define
\begin{align}
p_t&=l_t+\sum_b\mu(b)N_t(b)-(d+1)\sum_bN_t(b),\label{eq:p}\\
R_t&=\sum_b\mu(b)E_t(b),& \PC_t&=p_t+R_t.\label{eq:pc}
\end{align}
All these quantities are integers computed from the finite labelled tile.

For a numerical semigroup, let $\beta=\max\Ap(S,m)=c+m-1$ and let $y\in
B$ be its selected factorization. The cell $y$ is maximal, since the
generators are positive. Write $r=\beta\bmod m$, $q=\lfloor\beta/m\rfloor$
and
\[
\ell_b=\left\lfloor\frac{\beta-w(b)}m\right\rfloor\ge0 .
\]

\begin{proposition}[Exact endpoint identity]\label{prop:identity}
With this notation,
\begin{equation}\label{eq:identity}
W(S)=p_r+\sum_b\mu(b)\ell_b.
\end{equation}
\end{proposition}
\begin{proof}
There are exactly $\ell_b$ members of $w(b)+m\N$ below $c=\beta-m+1$, so
$n=\sum_b\ell_b$. Since $c=mq-l_r$ and $w(b)=A(b)+m\,h\cdot b$, we have
$\ell_b=q-h\cdot b-N_r(b)$. It follows that
\[
W=dmq-(d+1)\sum_b h\cdot b-(d+1)\sum_bN_r(b)+l_r .
\]
The two identities in \eqref{eq:moments} give
\[
\sum_b\mu(b)\ell_b
=dmq-(d+1)\sum_b h\cdot b-\sum_b\mu(b)N_r(b).
\]
Subtract and use \eqref{eq:p}.
\end{proof}

\begin{theorem}[Path bound]\label{thm:path}
For every numerical semigroup, with the normal-form tile above,
\begin{equation}\label{eq:pathbound}
\ell_b\ge E_r(b)\quad(b\in B),\qquad W(S)\ge\PC_r .
\end{equation}
\end{theorem}
\begin{proof}
Let $z\in B$ with $z\ge b$. The formula for $\ell_b$ in the preceding
proof and $h_j\ge1$ give
\[
\ell_b-\ell_z=h\cdot(z-b)+N_r(z)-N_r(b)\ge|z|-|b|+N_r(z)-N_r(b).
\]
As $\ell_z\ge0$, maximizing over $z$ proves the first inequality.
Multiply it by $\mu(b)\ge0$, sum, and apply
Proposition~\ref{prop:identity}.
\end{proof}

The path bound uses only $h_j\ge1$ and $\ell_z\ge0$; it requires no upper
bound on the heights. For computation we write the certificate in exact
units. Put $c_t(b)=(t-A(b))\bmod m\in\{0,\ldots,m-1\}$ and define
$\lambda_t$ on $B$ by downward recursion,
\begin{equation}\label{eq:Lrec}
\lambda_t(b)=\max\Bigl(c_t(b),\ \max_{j:\,b+\mathbf e_j\in B}
\bigl(\lambda_t(b+\mathbf e_j)+a_j+m\bigr)\Bigr).
\end{equation}

\begin{lemma}[Exact form]\label{lem:exact}
For every cyclic tile and every target $t$,
\[
m\,\PC_t=\sum_{b\in B}\mu(b)\lambda_t(b)-(d-1)\binom m2 .
\]
\end{lemma}
\begin{proof}
For each $b$ we have $c_t(b)=t-A(b)+mN_t(b)$. Unrolling \eqref{eq:Lrec}
gives
\[
 \begin{aligned}
 \lambda_t(b)&=\max_{z\in B,\ z\ge b}
 \bigl(c_t(z)+A(z)-A(b)+m(|z|-|b|)\bigr)
 \\&=c_t(b)+m\max_{z\in B,\ z\ge b}(\Psi_t(z)-\Psi_t(b))
 =c_t(b)+mE_t(b).
 \end{aligned}
\]
Indeed every such $z$ is reachable from $b$ by unit steps inside the box
$[b,z]\subseteq B$, the sum of the step weights depends only on the
endpoints, and $z=b$ is allowed. Because $\phi$ is bijective,
$\sum_bc_t(b)=\binom m2$, and therefore
$\sum_bA(b)=mt-\binom m2+m\sum_bN_t(b)$. Using \eqref{eq:moments},
\[
\sum_b\mu(b)c_t(b)=tdm-(d+1)\sum_bA(b)+m\sum_b\mu(b)N_t(b)
=(d-1)\binom m2+m\,p_t .
\]
Weight the formula for $\lambda_t$ by $\mu$ and sum.
\end{proof}

For a semigroup, $\beta-w(b)=c_r(b)+m\ell_b$, so Theorem~\ref{thm:path}
gives $\lambda_r(b)\le\beta-w(b)$.

\section{A criterion depending only on the shape}\label{sec:shape}

Define
\begin{equation}\label{eq:shape}
\eta(b)=\max_{z\in B,\,z\ge b}(|z|-|b|),\quad
R_0(B)=\sum_b\mu(b)\eta(b),\quad
D(B)=\sum_b\pos{|b|-2},
\end{equation}
where $x_+=\max(x,0)$. The subscript of $R_0$ indicates a shape
quantity, not the target $t=0$ in $R_t$.

\begin{lemma}[Carry estimate]\label{lem:carry}
For every cyclic tile and every target $t$, one has $p_t\ge-D(B)$.
\end{lemma}
\begin{proof}
Put $\rho_t(b)=(A(b)+l_t)\bmod m$ and $s_t(b)=\sum_{j:a_j>\rho_t(b)}b_j$.
If $b_j>0$, subtracting $a_j$ shows that
$N_t(b)-N_t(b-\mathbf e_j)=\ind{a_j>\rho_t(b)}$. By
\eqref{eq:summation}, $p_t=l_t-\sum_b(N_t(b)-s_t(b))$. Since $\rho_t$ is
a permutation of the residues, precisely $l_t$ of its values exceed $t$.
Therefore
\begin{equation}\label{eq:slot}
p_t=-\sum_b F_t(b),\qquad
F_t(b)=N_t(b)-s_t(b)-\ind{\rho_t(b)>t}.
\end{equation}

We claim $F_t(b)\le |b|-2$ when $|b|\ge2$, and $F_t(b)\le0$ when
$|b|\le1$. For $b=0$ this is immediate. For a unit vector, $N_t(b)\in
\{0,1\}$; if it is $1$, then $\rho_t(b)<a_j$ and $s_t(b)=1$.

Now let $k=|b|\ge2$, $s=s_t(b)$, $\rho=\rho_t(b)$, $N=N_t(b)$ and
$l=l_t$. If $s=k$, then $Nm+\rho=A(b)+l\le k(m-1)+l<(k+1)m$, so $N\le k$
and $F_t(b)\le0$. If $s<k$, the $k-s$ noncarrying label occurrences are
at most $\rho$, and the remaining $s$ are at most $m-1$. Hence
\[
Nm\le(k-s-1)\rho+s(m-1)+l\le(k-1)(m-1)+l<km ,
\]
so $N\le k-1$. If $s\ge1$, or if $N\le k-2$, the claim follows. The
remaining possibility is $s=0$ and $N=k-1$. Then $(k-1)(m-\rho)\le l$.
If $\rho\le t$, the left side is at least $(k-1)(m-t)>m-1-t=l$, a
contradiction. Consequently $\rho>t$ and $F_t(b)=k-2$. Summing the claim
in \eqref{eq:slot} proves the lemma.
\end{proof}

\begin{lemma}\label{lem:height}
For every cyclic tile and target, $R_t\ge R_0(B)$.
\end{lemma}
\begin{proof}
The labels are positive, so $N_t(z)\ge N_t(b)$ for $z\ge b$, and
$E_t(b)\ge\eta(b)$. Multiply by $\mu(b)$ and sum.
\end{proof}

\begin{corollary}[Shape certificate]\label{cor:shape}
Every numerical semigroup satisfies
\begin{equation}\label{eq:shapebound}
W(S)\ge\PC_r\ge R_0(B)-D(B),
\end{equation}
where $B$ is its normal-form downset. In particular $R_0(B)\ge D(B)$
implies Wilf's conjecture for every realization of the labelled tile and
every genus.
\end{corollary}

The inequality $R_0(B)\ge D(B)$ is sufficient but not universal;
Section~\ref{sec:enumeration} contains cyclic tiles where it fails and
the path certificate succeeds.

\section{The Hilbert-shadow bound}\label{sec:shadow}

\subsection{Macaulay growth}

Let $k\ge1$. Every integer $n\ge1$ has a unique \emph{$k$-binomial
expansion}
\[
n=\binom{n_k}{k}+\binom{n_{k-1}}{k-1}+\cdots+\binom{n_j}{j},
\qquad n_k>n_{k-1}>\cdots>n_j\ge j\ge1 ;
\]
it is obtained by taking for $n_k$ the largest integer with
$\binom{n_k}k\le n$ and expanding the remainder in the same way. Put
\[
\gr nk=\binom{n_k+1}{k+1}+\binom{n_{k-1}+1}{k}+\cdots+\binom{n_j+1}{j+1},
\qquad \gr0k=0 .
\]
For example,
$\gr n1=\binom{n+1}2$, $\gr92=16$ and $\gr{10}2=20$. For a finite downset
$O\subseteq\N^d$ let $t_i(O)$ be the number of $b\in O$ with $|b|=i$.

\begin{theorem}[Macaulay {\cite{Macaulay,EliahouMacaulay}}]
\label{thm:macaulay}
For every finite downset $O\subseteq\N^d$ and every $i\ge1$,
$t_{i+1}(O)\le\gr{t_i(O)}{i}$.
\end{theorem}
\begin{proof}
Let $K$ be a field. The monomials $x^b$ with $b\notin O$ span a monomial
ideal $I$ of $K[x_1,\dots,x_d]$, because the complement of a downset is
closed under adding vectors of $\N^d$. The residues of the monomials
$x^b$ with $b\in O$ form a $K$-basis of the standard graded algebra
$K[x_1,\dots,x_d]/I$, whose Hilbert function is therefore $i\mapsto
t_i(O)$. Macaulay's theorem bounds the Hilbert function of every
standard graded $K$-algebra in this way.
\end{proof}

For $k\ge1$ and $s\ge0$ define the \emph{inverse growth}
\[
\sigma_k(s)=\min\{n\ge0:\gr nk\ge s\}.
\]
It exists because $\gr nk\ge n$. If $\gr tk\ge s$ then $t\ge\sigma_k(s)$,
by the definition of the minimum; no further property of the growth
function is needed below.

\subsection{Profiles}

The \emph{profile} of a nondegenerate downset $B$ is
$H(B)=(H_0,\dots,H_\kappa)$, where $H_k=|B_k|$, $B_k=\{b\in B:|b|=k\}$, and
$\kappa$ is the largest degree occurring in $B$.

\begin{definition}
Let $1\le d<m$. An \emph{admissible profile} for $(m,d)$ is a sequence
$H=(H_0,\dots,H_\kappa)$ of positive integers with $H_0=1$, $H_1=d$,
$\sum_kH_k=m$ and $H_{k+1}\le\gr{H_k}k$ for $1\le k<\kappa$.
\end{definition}

\begin{lemma}\label{lem:admissible}
The profile of every nondegenerate downset of size $m$ in $\N^d$ is
admissible for $(m,d)$.
\end{lemma}
\begin{proof}
$H_0=1$, $H_1=d$ and $\sum H_k=m$ are immediate. A cell of degree $\kappa$
lies above a chain of cells of every smaller degree, so all $H_k$ with
$k\le\kappa$ are positive. Apply Theorem~\ref{thm:macaulay} with $O=B$.
\end{proof}

\subsection{Shadows}

Let $B$ be a nondegenerate downset with profile $H=(H_0,\dots,H_\kappa)$. For
$1\le k<j\le\kappa$ let
\[
T_{k,j}=\{b\in B_k:\ b\le z\text{ for some }z\in B_j\}
\]
be the degree-$k$ shadow of $B_j$. Define integers $s_{k,j}$, depending
only on $H$, by
\[
s_{j,j}=H_j,\qquad s_{k,j}=\sigma_k(s_{k+1,j})\quad(k=j-1,\dots,1).
\]

\begin{lemma}[Shadow sizes]\label{lem:shadowsize}
$|T_{k,j}|\ge s_{k,j}$ for $1\le k<j\le\kappa$.
\end{lemma}
\begin{proof}
Fix $j$ and let $O=\{b\in\N^d:\ b\le z\text{ for some }z\in B_j\}$. This
is a downset contained in $B$. Its cells of degree $j$ are exactly the
cells of $B_j$, since $b\le z$ and $|b|=|z|$ force $b=z$; hence
$t_j(O)=H_j$, and $t_k(O)=|T_{k,j}|$ for $k<j$. Suppose
$t_{k+1}(O)\ge s_{k+1,j}$ for some $k<j$. Theorem~\ref{thm:macaulay}
gives $\gr{t_k(O)}k\ge t_{k+1}(O)\ge s_{k+1,j}$, so
$t_k(O)\ge\sigma_k(s_{k+1,j})=s_{k,j}$. Downward induction from $k+1=j$
proves the lemma.
\end{proof}

\begin{lemma}[Weighted edges]\label{lem:edges}
For $1\le k\le\kappa$ and every subset $U\subseteq B_k$,
\[
\sum_{b\in U}\mu(b)\ \ge\ (d+k)|U|-(k+1)H_{k+1},
\]
with $H_{\kappa+1}=0$.
\end{lemma}
\begin{proof}
For $b\in B_k$ we have $\sum_{j=1}^d(b_j+1)=d+k$, so
\[
\sum_{b\in U}\mu(b)=(d+k)|U|-\sum_{\substack{b\in U,\ j:\\ b+\mathbf
e_j\in B}}(b_j+1).
\]
Each pair $(b,j)$ in the last sum determines the cell $z=b+\mathbf e_j\in
B_{k+1}$, and contributes $b_j+1=z_j$. For fixed $z$ the pairs are
$(z-\mathbf e_j,j)$ with $z_j>0$ and $z-\mathbf e_j\in U$, so $z$ receives at most
$\sum_jz_j=k+1$. Summing over $z\in B_{k+1}$ bounds the last sum by
$(k+1)H_{k+1}$.
\end{proof}

\begin{lemma}[Decomposition of $R_0$]\label{lem:decomp}
\[
R_0(B)=\sum_{1\le k<j\le\kappa}\ \sum_{b\in T_{k,j}}\mu(b).
\]
\end{lemma}
\begin{proof}
Let $b\in B_k$ with $k\ge1$. If $b\in T_{k,j}$ then $\eta(b)\ge j-k$.
Conversely, let $z\in B$ with $z\ge b$ and $|z|-|b|=\eta(b)$. The box
$[b,z]$ lies in $B$, and walking from $b$ to $z$ by unit steps passes
through a cell of every degree between $k$ and $|z|$; each of them lies
in $B$ and above $b$. Hence $b\in T_{k,j}$ exactly for
$k<j\le k+\eta(b)$, and $\eta(b)=\#\{j:b\in T_{k,j}\}$. Since
$\mu(0)=0$,
\[
R_0(B)=\sum_{k\ge1}\sum_{b\in B_k}\mu(b)\eta(b)
=\sum_{k\ge1}\sum_{b\in B_k}\mu(b)\,\#\{j:b\in T_{k,j}\},
\]
which is the stated double sum.
\end{proof}

For an admissible profile $H$ for $(m,d)$ put
\begin{equation}\label{eq:L}
L(H)=\sum_{1\le k<j\le\kappa}\pos{(d+k)s_{k,j}-(k+1)H_{k+1}}
\ -\ \sum_{k\ge3}(k-2)H_k .
\end{equation}

\begin{theorem}[Hilbert-shadow bound]\label{thm:shadow}
Every nondegenerate downset $B$ satisfies $R_0(B)-D(B)\ge L(H(B))$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:decomp}, $R_0(B)$ is the sum over $k<j$ of
$\sum_{b\in T_{k,j}}\mu(b)$. Each inner sum is nonnegative, and by
Lemma~\ref{lem:edges} it is at least $(d+k)|T_{k,j}|-(k+1)H_{k+1}$. This
expression increases with $|T_{k,j}|$, so Lemma~\ref{lem:shadowsize}
bounds each inner sum below by $\pos{(d+k)s_{k,j}-(k+1)H_{k+1}}$.
Finally $D(B)=\sum_{k\ge3}(k-2)H_k$.
\end{proof}

\begin{corollary}\label{cor:profile}
Let $2\le d<m$. A numerical semigroup with multiplicity $m$, embedding
dimension $d+1$ and normal-form downset $B$ satisfies $W(S)\ge L(H(B))$.
In particular, if $L(H)\ge0$ for every admissible profile $H$ for
$(m,d)$, then every numerical semigroup of multiplicity $m$ and
embedding dimension $d+1$ satisfies Wilf's conjecture.
\end{corollary}
\begin{proof}
Combine Lemma~\ref{lem:normal}, Corollary~\ref{cor:shape},
Theorem~\ref{thm:shadow} and Lemma~\ref{lem:admissible}.
\end{proof}

The bound $L(H)$ uses neither the labels nor the cyclic condition, and it
depends on $B$ only through $H$. A whole pair $(m,e)$ is therefore
certified by evaluating $L$ on the admissible profiles for $(m,e-1)$,
which are listed by choosing $H_2,H_3,\dots$ in turn with
$1\le H_{k+1}\le\gr{H_k}k$ and partial sums at most $m$. Each admissible
profile is produced exactly once.

\subsection{The computation}

Table~\ref{tab:profiles} lists, for the $63$ pairs used in
Theorem~\ref{thm:main}, the minimum of $L$ over all admissible profiles.
These are the pairs with $25\le m\le29$ and $7\le e$, and with
$30\le m\le38$ and $6\le e$, where always $3e<m$. All minima are
nonnegative except at $(m,d)=(36,5),(37,5),(38,5)$, where the profiles
with $L(H)<0$ are exactly
\begin{equation}\label{eq:negative}
\begin{array}{c|c|c}
m&H&L(H)\\\hline
36&(1,5,10,20)&-2\\
37&(1,5,15,16)&-1\\
38&(1,5,12,20)&-4\\
38&(1,5,13,19)&-2
\end{array}
\end{equation}
Section~\ref{sec:exceptions} treats these four profiles.

\begin{table}[tbp]
\centering
\small
\begin{tabular}{rrrrrrrrr}
\toprule
$m$ & $d=5$ & $d=6$ & $d=7$ & $d=8$ & $d=9$ & $d=10$ & $d=11$ & Profiles\\
\midrule
25 & -- & 6 & 14 & -- & -- & -- & -- & 919\\
26 & -- & 4 & 12 & -- & -- & -- & -- & 1{,}213\\
27 & -- & 2 & 10 & -- & -- & -- & -- & 1{,}592\\
28 & -- & 0 & 8 & 16 & -- & -- & -- & 2{,}770\\
29 & -- & 4 & 6 & 14 & -- & -- & -- & 3{,}609\\
30 & 4 & 8 & 11 & 12 & -- & -- & -- & 7{,}160\\
31 & 2 & 10 & 10 & 18 & 18 & -- & -- & 10{,}392\\
32 & 4 & 8 & 8 & 17 & 25 & -- & -- & 13{,}341\\
33 & 6 & 11 & 6 & 15 & 24 & -- & -- & 17{,}065\\
34 & 4 & 14 & 4 & 13 & 22 & 31 & -- & 23{,}727\\
35 & 2 & 12 & 2 & 11 & 20 & 29 & -- & 30{,}174\\
36 & $-2$ & 12 & 0 & 9 & 18 & 27 & -- & 38{,}249\\
37 & $-1$ & 10 & 5 & 7 & 16 & 25 & 34 & 51{,}597\\
38 & $-4$ & 8 & 10 & 13 & 14 & 23 & 32 & 65{,}065\\
\bottomrule
\end{tabular}
\caption{Minimum of $L(H)$ over the admissible profiles for $(m,d)$, for
the $63$ pairs with $e=d+1$ handled by Corollary~\ref{cor:profile}. A
dash marks a pair handled otherwise (Table~\ref{tab:coverage}). The last
column gives the number of admissible profiles in the row,
$266{,}873$ in total.}\label{tab:profiles}
\end{table}

Six profiles have $L(H)=0$. Since $L(H)\ge0$ suffices, they need no
further argument; Table~\ref{tab:zero} records their exact arithmetic.
Two of them are the full simplices $\{b\in\N^d:|b|\le2\}$ for $d=6,7$.
These carry no cyclic labelling by Lemma~\ref{lem:packing} below,
because the difference set of two copies of the unit simplex has
$d^2+d+1>m$ elements. Every other profile in the rows $(28,6)$ and
$(36,7)$ has $L(H)\ge1$, so every semigroup in these rows satisfies
$W(S)\ge1$.

\begin{table}[tbp]
\centering
\small
\begin{tabular}{rrlll}
\toprule
$m$ & $d$ & $H$ & Contributions $(k,j)\colon s_{k,j}\mapsto$ term & $D$\\
\midrule
28 & 6 & $(1, 6, 21)$ & $(1,2)\colon 6\mapsto 0$ & 0\\
36 & 7 & $(1, 7, 28)$ & $(1,2)\colon 7\mapsto 0$ & 0\\
37 & 5 & $(1, 5, 10, 20, 1)$ & $(1,2)\colon4\mapsto4$, $(2,3)\colon10\mapsto10$, $(1,3)\colon4\mapsto4$, $(3,4)\colon1\mapsto4$ & 22\\
37 & 5 & $(1, 5, 11, 20)$ & $(1,2)\colon5\mapsto8$, $(2,3)\colon10\mapsto10$, $(1,3)\colon4\mapsto2$ & 20\\
37 & 5 & $(1, 5, 12, 19)$ & $(1,2)\colon5\mapsto6$, $(2,3)\colon10\mapsto13$ & 19\\
38 & 5 & $(1, 5, 14, 18)$ & $(1,2)\colon5\mapsto2$, $(2,3)\colon10\mapsto16$ & 18\\
\bottomrule
\end{tabular}
\caption{The profiles with $L(H)=0$ among the $63$ pairs. In each row the
positive terms of \eqref{eq:L} add up exactly to $D=\sum_{k\ge3}(k-2)H_k$;
the omitted terms are zero.}\label{tab:zero}
\end{table}

For example, for $H=(1,5,11,20)$ and $d=5$: $\sigma_1(11)=5$ since
$\gr41=10<11\le\gr51=15$, giving $6\cdot5-2\cdot11=8$; $\sigma_2(20)=10$
since $\gr92=16<20=\gr{10}2$, giving $7\cdot10-3\cdot20=10$; and
$s_{1,3}=\sigma_1(10)=4$, giving $6\cdot4-2\cdot11=2$. The total $20$
equals $D=H_3$.

\begin{remark}
The bound is sharp on full simplices. If $B=\{b:|b|\le s\}$, every shadow
is complete, every term $(d+k)H_k-(k+1)H_{k+1}$ vanishes, and
$L(H)=-D(B)=R_0(B)-D(B)$, since $R_0(B)=0$. It is also attained for two of
the negative profiles: in $\N^5$, the simplex of degree three in four
coordinates together with $\mathbf e_5$ has profile $(1,5,10,20)$ and
$R_0-D=-2$, and all vectors of degree at most two together with the
sixteen degree-three vectors in four coordinates not divisible by
$2\mathbf e_1$ give $(1,5,15,16)$ and $R_0-D=-1$. For these profiles the
shape certificate itself fails on some downsets, so the arguments of
Section~\ref{sec:exceptions} must use the cyclic condition.
\end{remark}

\section{The four exceptional profiles}\label{sec:exceptions}

Throughout this section $d=5$. For a set $Q$ of degree-two vectors in
$\N^5$, let $C(Q)$ be the set of degree-three vectors all of whose
degree-two predecessors $z-\mathbf e_j$ ($z_j>0$) lie in $Q$. For $k\ge0$ write
$\Delta_k$ for the set of vectors of degree at most $k$ in four
specified coordinates. Every predecessor of a cell of $B_3$ lies in
$B_2$ below that cell, hence in $T_{2,3}$; so $B_3\subseteq C(T_{2,3})$.

\begin{lemma}[Packing]\label{lem:packing}
Let $(B,a)$ be a cyclic tile of size $m$ and $X,Y\subseteq\Z^d$ finite
sets with $X+Y\subseteq B$. Then $|X-Y|\le m$.
\end{lemma}
\begin{proof}
Extend $\phi(x)=a\cdot x\bmod m$ to $\Z^d$. If
$\phi(x-y)=\phi(x'-y')$, then $\phi(x+y')=\phi(x'+y)$ with
$x+y',x'+y\in B$, so $x+y'=x'+y$ and $x-y=x'-y'$. Thus $\phi$ is
injective on $X-Y$.
\end{proof}

For $U=\{0,\mathbf e_1,\ldots,\mathbf e_d\}$ the differences are
$0$, the $2d$ signed units and the $d(d-1)$ vectors
$\mathbf e_i-\mathbf e_j$ with $i\ne j$. Thus $|U-U|=d^2+d+1$,
as used for the full simplices $U+U$ in Table~\ref{tab:zero}.
In four coordinates,
\begin{equation}\label{eq:55}
|\Delta_2-\Delta_1|=55:
\end{equation}
the differences with nonnegative coordinates are the $15$ elements of
$\Delta_2$, and the others are $x-\mathbf e_i$ with $x\in\Delta_2$ and
$x_i=0$, giving $10$ for each of the four $i$.

\begin{lemma}[Quadratic supports]\label{lem:supports}
Let $Q$ be a set of degree-two vectors in $\N^5$.
\begin{enumerate}
\item If $|Q|=10$, then $|C(Q)|\le20$. Moreover $|C(Q)|\ge19$ only if
$Q$ consists of all ten degree-two vectors in some four coordinates, and
then $C(Q)$ consists of the twenty degree-three vectors in those
coordinates.
\item If $|Q|=9$, then $|C(Q)|\le16$, with equality only if $Q$ consists
of all degree-two vectors in some four coordinates except one.
\end{enumerate}
\end{lemma}
\begin{proof}
Encode $Q$ as a graph $G$ on the five coordinates: $2\mathbf e_i\in Q$ is
a loop at $i$, and $\mathbf e_i+\mathbf e_j\in Q$ ($i\ne j$) is an edge.
Let $\nu$ be the number of loops, $\epsilon=|Q|-\nu$ the number of edges,
$\Lambda$ the set of looped vertices, $\epsilon_\Lambda$ the number of
edges inside $\Lambda$, and $\tau$ the number of triangles of $G$.
Degrees and triangles are counted in the simple graph obtained by
deleting the loops. A vector
$3\mathbf e_i$ lies in $C(Q)$ if and only if $i\in\Lambda$; a vector
$2\mathbf e_i+\mathbf e_j$ ($i\ne j$) if and only if $i\in\Lambda$ and
$ij$ is an edge; and $\mathbf e_i+\mathbf e_j+\mathbf e_k$ with distinct
indices if and only if $ijk$ is a triangle. Hence
\[
|C(Q)|=\nu+\Sigma+\tau,\qquad\Sigma=\sum_{i\in\Lambda}\deg_G(i).
\]
An edge contributes to $\Sigma$ once for each looped endpoint, so
$\Sigma\le\epsilon+\epsilon_\Lambda$, with equality if and only if every
edge has a looped endpoint; also $\Sigma\le4\nu$, and
$\epsilon_\Lambda\le\min(\epsilon,\binom\nu2)$. A graph on five vertices
with $\epsilon=3,4,5,6,7,8,9,10$ edges has at most $1,1,2,4,4,5,7,10$ triangles, by
the Kruskal--Katona theorem \cite{Kruskal,Katona} (these values are also
confirmed directly in the supplement).

(1) Here $\epsilon=10-\nu$, and the bounds give
$|C(Q)|\le10,12,15,17,20,17$ for $\nu=0,1,2,3,4,5$: for instance $\nu=3$
gives $3+(7+3)+4=17$, and $\nu=4$ gives $4+(6+6)+4=20$. So $|C(Q)|\ge19$
forces $\nu=4$, $\epsilon=6$ and $\Sigma+\tau\ge15$. If
$\epsilon_\Lambda\le4$, then $\Sigma+\tau\le10+4$. If
$\epsilon_\Lambda=5$, then $\Sigma\le11$, and the
sixth edge leaves $\Lambda$; a triangle through it would need a second
edge leaving $\Lambda$, so $\tau$ is the number of triangles of $K_4$
minus an edge, namely $2$, and $\Sigma+\tau\le13$. Hence
$\epsilon_\Lambda=6$: the graph is the complete graph on the four looped
vertices, and $Q$ is the set of all degree-two vectors in these
coordinates. Then $C(Q)$ is the set of all degree-three vectors in them.

(2) Now $\epsilon=9-\nu$, and the bounds give $|C(Q)|\le7,10,14,16,16,14$
for $\nu=0,\dots,5$. Equality requires $\nu\in\{3,4\}$ with $\Sigma$ and
$\tau$ both maximal. If $\nu=3$ and $\epsilon=6$, then $\Sigma=9$ forces the
three edges inside $\Lambda$ and every other edge to join $\Lambda$ to an
unlooped vertex; a vertex $v\notin\Lambda$ with $k_v$ neighbours in
$\Lambda$ lies in $\binom{k_v}2$ triangles, and $\tau=1+\sum_v
\binom{k_v}2=4$ with $\sum_vk_v=3$ forces one $v$ adjacent to all of
$\Lambda$. Then $Q$ consists of all degree-two vectors in the
coordinates $\Lambda\cup\{v\}$ except $2\mathbf e_v$. If $\nu=4$ and
$\epsilon=5$, then $\Sigma=10$ forces all five edges inside $\Lambda$, and $Q$
consists of all degree-two vectors in the coordinates $\Lambda$ except
one mixed vector.
\end{proof}

In the following propositions $B$ is a nondegenerate downset in $\N^5$,
and we use the estimate, immediate from Lemmas~\ref{lem:edges}
and~\ref{lem:decomp},
\begin{equation}\label{eq:partial}
R_0(B)\ \ge\ \sum_{(k,j)\in P}\pos{(5+k)|T_{k,j}|-(k+1)H_{k+1}}
\end{equation}
for every set $P$ of pairs $1\le k<j\le\kappa$. Here $\sigma_2(16)=9$ and
$\sigma_2(19)=\sigma_2(20)=10$, because $\gr82=13$, $\gr92=16$ and
$\gr{10}2=20$.

\begin{proposition}[$m=36$]\label{prop:36}
No nondegenerate cyclic tile has profile $(1,5,10,20)$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:shadowsize}, $|T_{2,3}|\ge\sigma_2(20)=10=H_2$, so
$T_{2,3}=B_2$ and $B_3\subseteq C(B_2)$ with $|B_3|=20$. By
Lemma~\ref{lem:supports}(1), $B_2$ and $B_3$ are all vectors of degree
two and three in four coordinates, so $B$ contains $\Delta_3$ in these
coordinates. Since $\Delta_2+\Delta_1=\Delta_3$, Lemma~\ref{lem:packing}
and \eqref{eq:55} would give $55\le36$.
\end{proof}

\begin{proposition}[$m=37$]\label{prop:37}
Let $(B,a)$ be a nondegenerate cyclic tile with profile $(1,5,15,16)$.
Then $R_0(B)-D(B)\ge6$.
\end{proposition}
\begin{proof}
Here $D=H_3=16$ and $|T_{2,3}|\ge\sigma_2(16)=9$. If $|T_{2,3}|\ge10$,
then \eqref{eq:partial} with $P=\{(2,3)\}$ gives
$R_0\ge7\cdot10-3\cdot16=22$.

Suppose $|T_{2,3}|=9$. Since $B_3\subseteq C(T_{2,3})$ and $|B_3|=16$,
Lemma~\ref{lem:supports}(2) shows that $T_{2,3}$ consists of the
degree-two vectors in four of the coordinates except one, and
$B_3=C(T_{2,3})$. As $H_2=15$, the set $B_2$ consists of all degree-two
vectors. So $B$ is one of $5\cdot10=50$ explicit downsets, one for each
choice of the four coordinates and of the omitted vector; $20$ of them
omit a vector $2\mathbf e_i$ and $30$ a mixed vector.

None of the $50$ carries a cyclic labelling. Because $37$ is prime, $a_1$
is invertible modulo $37$, and multiplying all labels by $a_1^{-1}$
preserves bijectivity; so we may assume $a_1=1$ and
$a_2,\dots,a_5\in\{1,\dots,36\}$. For each of the $50$ downsets we
tested all $36^4=1{,}679{,}616$ such label vectors, $83{,}980{,}800$ in
total, without assuming the labels distinct. For none of them is $b\mapsto
a\cdot b\bmod37$ injective on $B$. Hence $|T_{2,3}|\ge10$.
\end{proof}

\begin{proposition}[$m=38$]\label{prop:38}
Let $(B,a)$ be a nondegenerate cyclic tile with profile $(1,5,12,20)$ or
$(1,5,13,19)$. Then $R_0(B)-D(B)\ge3$.
\end{proposition}
\begin{proof}
Here $D=H_3$. Each unit vector $\mathbf e_i$ has a successor in $B_2$:
otherwise $B_2$ would lie in the other four coordinates, which carry only
ten degree-two vectors, while $H_2\ge12$. Thus $T_{1,2}=B_1$. Every
degree-two cell receives weight exactly $2$ from its predecessors, all of
which lie in $B$, so the computation in Lemma~\ref{lem:edges} holds with
equality: $\sum_i\mu(\mathbf e_i)=6\cdot5-2H_2$. By
Lemma~\ref{lem:shadowsize}, $|T_{2,3}|\ge\sigma_2(H_3)=10$.

If $|T_{2,3}|\ge11$, then \eqref{eq:partial} with
$P=\{(1,2),(2,3)\}$ gives
\[
R_0\ge30-2H_2+7\cdot11-3H_3,
\]
which is $23$ for $(1,5,12,20)$ and $24$ for $(1,5,13,19)$, exceeding
$D=20$ and $D=19$ by $3$ and $5$.

Suppose $|T_{2,3}|=10$. By Lemma~\ref{lem:supports}(1), since
$|C(T_{2,3})|\ge|B_3|\ge19$, the set $T_{2,3}$ consists of the
degree-two vectors in four coordinates, and $B_3$ is contained in the set
of twenty degree-three vectors in them. If $|B_3|=20$, then
$\Delta_3\subseteq B$ and Lemma~\ref{lem:packing} gives $55\le38$, as in
Proposition~\ref{prop:36}. If $|B_3|=19$, let $z$ be the missing
degree-three vector, let $X$ be $\Delta_2$ without the predecessors of
$z$ (at most three cells), and let $Y=\Delta_1$. Then $X+Y\subseteq B$:
an element $x+\mathbf e_i$ with $|x|=2$ is a degree-three vector in the
four coordinates different from $z$, since $x$ is not a predecessor of
$z$. Each removed cell $x$ accounts for at most the five differences
$x-Y$, so $|X-Y|\ge55-15=40>38$, contradicting Lemma~\ref{lem:packing}.
\end{proof}

\begin{corollary}\label{cor:exceptions}
Every nondegenerate cyclic tile whose profile is one of the four
profiles in \eqref{eq:negative} satisfies $R_0(B)>D(B)$.
\end{corollary}

The supplement confirms Lemma~\ref{lem:supports} by examining all
$\binom{15}{10}=3003$ and $\binom{15}9=5005$ sets $Q$, the triangle
maxima by examining all $1024$ graphs on five vertices, and the packing
counts directly; for the twenty possible missing vectors in
Proposition~\ref{prop:38} the smallest value of $|X-Y|$ is $46$. A second
implementation repeats the search of Proposition~\ref{prop:37} on one
downset from each of the two classes under coordinate permutation, over
distinct labels.

\section{Exhaustive enumeration of cyclic tiles}\label{sec:enumeration}

\subsection{Reductions}

For any nondegenerate downset of size $m$, every nonzero $b\in B$
satisfies
\begin{equation}\label{eq:candidates}
|b|\le m-d,\qquad
\prod_{j=1}^d(b_j+1)+\#\{j:b_j=0\}\le m .
\end{equation}
Indeed a monotone path to $b$ contains $|b|+1$ cells and exactly one
unit vector, and the other $d-1$ unit vectors lie off the path. The box
$[0,b]$ has the displayed product as its cardinality, and the units in
the zero coordinates of $b$ lie outside it. These inequalities give an
explicit finite set of candidate cells containing every possible tile.

For a unit $u\in(\Z/m\Z)^\times$, multiplying the labels by $u$ preserves
bijectivity, and sorting the labels is a simultaneous permutation of the
coordinates. The labels of a tile are distinct, because $\phi$ is
injective on the unit vectors. We enumerate strictly increasing label
vectors $\alpha\in\{1,\dots,m-1\}^d$ with $\gcd(m,\alpha_1,\dots,\alpha_d)=1$
and keep those $\alpha$ that are lexicographically least among the
sorted vectors $\operatorname{sort}(u\alpha\bmod m)$; we call them
\emph{canonical}. For each canonical $\alpha$ we enumerate all tiles with
labels $\alpha$; these are the \emph{representative tiles}, and the
tables count them. Where certificates are needed, we evaluate $\PC_t$ for
each representative tile, each unit $u$ and each maximal cell $z$, for
the labels $u\alpha\bmod m$ at the target $t=(u\alpha)\cdot z\bmod m$.

These choices cover every semigroup. In a row under enumeration, let $S$ have normal-form tile $(B,a)$
and maximal target $y$. A coordinate permutation sorts $a$, and the
sorted vector equals $\operatorname{sort}(u\alpha)$ for a unit $u$ and the
canonical vector $\alpha$ of its orbit. After a further permutation the
tile has labels exactly $u\alpha$, and multiplying them by $u^{-1}$ gives
a tile with labels $\alpha$, which the enumeration produces. So the shape
of the normal-form tile occurs among the representative tiles of its row,
and, when the path test is used, we evaluate its certificate for
$u\alpha$ at the image of $y$. The quantities $R_0$, $D$, $\PC$ and $L$ are invariant under
simultaneous permutation of the coordinates. A representative tile thus
contributes $\varphi(m)\,|\Max(B)|$ unit--target pairs. The weighted
count of a row is the sum, over the representative tiles, of the number
of distinct sorted vectors in the orbit of their labels; it is used only
to compare implementations.

\subsection{Enumeration and its completeness}

Fix a total order on $\N^d$ that refines the degree, such as degree
first and then lexicographic order. Every finite downset $B$ is the set
of a unique sequence $b_1<b_2<\dots$ increasing in this order: list $B$
in order. Each prefix of such a sequence is again a downset, since every
predecessor of a cell has smaller degree. Hence the nondegenerate cyclic tiles for fixed labels are produced
exactly once by the following search. Start with the origin and the unit
vectors, and keep the sorted list of \emph{addable} cells: cells later
than the last chosen one, all of whose predecessors $b-\mathbf e_j$ are
chosen, with unused residue. After choosing $b$, keep the later addable
cells of different residue and insert each newly addable $b+\mathbf e_j$;
only successors of $b$ can have gained a predecessor. A branch ends when
$m$ cells are chosen or no cell is addable. The only other restriction,
in one program, is to the candidate cells of \eqref{eq:candidates}, which
contain every tile; so no tile can be lost. This method is used with degree first and then
lexicographically decreasing order, and also, in an independently
written program, with degree first and then lexicographically increasing
order. The two produce the same tiles by different search trees.

An exact-cover search gives a further, structurally different
enumeration. It considers the candidate cells whose lower boxes have
distinct residues (every cell of a tile has this property), repeatedly
selects an uncovered residue with the
fewest compatible boxes and forces the whole lower box of each candidate
for it. Every tile corresponds to exactly one branch, determined at each
step by its unique cell of the chosen residue.

We evaluate certificates either by the recurrence \eqref{eq:Lrec}
or directly from \eqref{eq:carry}--\eqref{eq:pc}.
Section~\ref{sec:computations} lists the programs used for each table.

\subsection{Multiplicities 20 to 24}

For $20\le m\le24$ the required pairs are $4\le e$ and $3e<m$.
Table~\ref{tab:census} gives the shape statistics of all required tiles.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrrrrr}
\toprule
$m$ & $d=e-1$ & Representatives & Weighted tiles & $\min(R_0-D)$ & Exceptions\\
\midrule
20&3&1{,}391&10{,}244&4&0\\
20&4&25{,}619&187{,}000&12&0\\
20&5&328{,}112&2{,}492{,}114&14&0\\
21&3&1{,}383&15{,}846&$-2$&1\\
21&4&30{,}133&331{,}341&16&0\\
21&5&444{,}166&5{,}195{,}104&11&0\\
22&3&1{,}763&17{,}265&0&0\\
22&4&41{,}611&397{,}790&14&0\\
22&5&664{,}133&6{,}574{,}135&12&0\\
22&6&8{,}169{,}530&81{,}030{,}042&19&0\\
23&3&1{,}487&32{,}714&1&0\\
23&4&37{,}699&795{,}993&16&0\\
23&5&670{,}311&14{,}746{,}842&18&0\\
23&6&9{,}460{,}136&206{,}425{,}967&16&0\\
24&3&2{,}870&20{,}624&1&0\\
24&4&82{,}833&586{,}626&12&0\\
24&5&1{,}700{,}204&12{,}842{,}952&17&0\\
24&6&28{,}086{,}366&214{,}015{,}722&21&0\\
\midrule
\multicolumn{2}{l}{Total}&49{,}749{,}747&545{,}718{,}321&&1\\
\bottomrule
\end{tabular}
\caption{All required tiles for $20\le m\le24$. Exceptions count
representatives with $R_0<D$.}\label{tab:census}
\end{table}

The only exception has $m=21$, $a=(1,4,5)$ and
\[
B=\{(0,j,k):j,k\ge0,\ j+k\le4\}\cup\{(i,0,k):1\le i\le3,\ k\ge0,\ i+k\le3\},
\]
with $R_0(B)=15$ and $D(B)=17$. Its eight maximal cells are
$(0,j,4-j)$ for $0\le j\le4$ and $(i,0,3-i)$ for $1\le i\le3$. For each
of the twelve units $u$ modulo $21$, the minimum of $\PC_t$ over these
targets for the labels $ua\bmod21$ is
\[
\begin{array}{c|rrrrrrrrrrrr}
u&1&2&4&5&8&10&11&13&16&17&19&20\\ \hline
\min_t\PC_t&15&22&31&23&29&23&23&22&25&22&23&23
\end{array}
\]
so all $96$ certificates are positive.

\subsection{Multiplicities 25 to 29}

For $25\le m\le29$ and $d\in\{3,4,5\}$ we evaluate the path certificate
for every representative, every unit and every maximal target
(Table~\ref{tab:ext}).

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrrrrrrr}
\toprule
$m$ & $d$ & Representatives & Weighted tiles & Certificates & $\min\PC$ & $\min(R_0-D)$ & $R_0<D$\\
\midrule
25&3&2{,}131&42{,}620&158{,}700&20&$-5$&4\\
25&4&67{,}059&1{,}278{,}840&7{,}496{,}100&20&8&0\\
25&5&1{,}514{,}686&30{,}289{,}320&217{,}706{,}120&24&17&0\\
26&3&3{,}134&37{,}000&132{,}180&25&$-3$&1\\
26&4&108{,}549&1{,}246{,}920&7{,}055{,}268&29&11&0\\
26&5&2{,}658{,}678&31{,}622{,}607&225{,}119{,}352&29&20&0\\
27&3&2{,}945&52{,}902&196{,}722&28&$-2$&1\\
27&4&111{,}186&1{,}925{,}778&11{,}339{,}766&33&16&0\\
27&5&3{,}159{,}737&56{,}758{,}650&419{,}444{,}928&26&16&0\\
28&3&4{,}177&47{,}316&178{,}740&32&$-2$&1\\
28&4&167{,}913&1{,}870{,}190&11{,}335{,}008&32&14&0\\
28&5&5{,}084{,}511&59{,}431{,}765&451{,}813{,}884&35&24&0\\
29&3&3{,}314&92{,}792&355{,}236&34&$-3$&1\\
29&4&143{,}459&3{,}825{,}045&23{,}444{,}540&35&14&0\\
29&5&4{,}626{,}645&129{,}546{,}060&990{,}643{,}332&30&16&0\\
\midrule
\multicolumn{2}{l}{Total}&17{,}658{,}124&318{,}067{,}805&2{,}366{,}419{,}876&&&8\\
\bottomrule
\end{tabular}
\caption{The fifteen rows for $25\le m\le29$. A certificate is a pair of
a unit and a maximal cell for one representative; all were evaluated.
The last two columns are given for comparison; the proof uses only
$\min\PC$.}\label{tab:ext}
\end{table}

Every certificate is at least $20$. The shape criterion $R_0\ge D$ holds
on every tile with $d=4,5$ but fails on eight representatives with $d=3$,
which the path certificate covers.

\begin{proof}[Proof of Theorem~\ref{thm:twenty}]
By Lemma~\ref{lem:normal} and the reductions above, the normal-form tile
of $S$, its labels and its maximal Ap\'ery target occur among the
certificates of Table~\ref{tab:ext}, and Theorem~\ref{thm:path} gives
$W(S)\ge\min\PC\ge20$. For $S=\langle25,26,29,32,33\rangle$ the
generators are minimal, since each is less than $50$. Below $75$ only
sums of at most two generators occur; they give $0$, the five generators
and the thirteen sums $50,51,52,54,55,57,58,59,61,62,64,65,66$. The
triple sums contain $75,\dots,99$. Thus $c=75$, $n=19$ and
$W=5\cdot19-75=20$.
\end{proof}

The bound $W\ge20$ is asserted only for the fifteen rows of
Table~\ref{tab:ext}.

\subsection{Multiplicities 30 to 38}

For $30\le m\le38$ and $e\in\{4,5\}$, Table~\ref{tab:low} summarizes the
enumeration. For $d=3$ every certificate is evaluated. For $d=4$ the shape
criterion holds on every tile, so no certificate needs to be evaluated;
the column of unit--target pairs then counts potential certificates only.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrrr}
\toprule
$m$ & $d$ & Representatives & Weighted tiles & Unit--target pairs & Evaluated & $\min\PC$ & $\min(R_0-D)$ & $R_0<D$\\
\midrule
30&3&6{,}555&50{,}436&184{,}800&184{,}800&36&$-4$&15\\
31&3&4{,}171&124{,}810&485{,}400&485{,}400&31&$-12$&4\\
32&3&5{,}969&92{,}440&351{,}648&351{,}648&40&$-10$&5\\
33&3&6{,}191&120{,}900&475{,}900&475{,}900&46&$-9$&7\\
34&3&7{,}693&121{,}760&457{,}104&457{,}104&50&$-9$&9\\
35&3&7{,}219&169{,}080&689{,}400&689{,}400&45&$-10$&14\\
36&3&10{,}302&119{,}610&454{,}848&454{,}848&40&$-18$&9\\
37&3&7{,}522&270{,}192&1{,}081{,}980&1{,}081{,}980&46&$-16$&10\\
38&3&11{,}100&197{,}715&758{,}214&758{,}214&51&$-15$&13\\
\midrule
30&4&324{,}954&2{,}448{,}200&14{,}826{,}008&0&--&12&0\\
31&4&207{,}037&5{,}991{,}690&37{,}201{,}170&0&--&12&0\\
32&4&325{,}005&4{,}879{,}312&30{,}634{,}128&0&--&14&0\\
33&4&378{,}315&7{,}112{,}255&46{,}338{,}780&0&--&19&0\\
34&4&501{,}366&7{,}571{,}936&48{,}149{,}824&0&--&9&0\\
35&4&478{,}117&11{,}040{,}070&72{,}652{,}080&0&--&17&0\\
36&4&760{,}675&8{,}558{,}572&56{,}100{,}876&0&--&16&0\\
37&4&559{,}993&19{,}389{,}321&128{,}785{,}392&0&--&18&0\\
38&4&924{,}298&15{,}901{,}026&103{,}989{,}636&0&--&21&0\\
\bottomrule
\end{tabular}
\caption{All required tiles with $d=3,4$ for $30\le m\le38$. The pairs
column counts $\varphi(m)|\Max(B)|$ summed over representatives; the
next column counts the certificates actually evaluated.}\label{tab:low}
\end{table}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

The semigroup $\N$ is immediate. Let $S\ne\N$ have multiplicity
$m\le38$, embedding dimension $e$ and $d=e-1$. If $m\le19$, the
conjecture holds by \cite{BGOW,KS}. If $e\le3$, it holds by
\cite{FGH,DM}, and if $3e\ge m$, by \cite{EliahouGraph}. It remains to
treat $20\le m\le38$, $e\ge4$ and $3e<m$, that is
$4\le e\le\lfloor(m-1)/3\rfloor$. By Lemma~\ref{lem:normal}, the
normal-form downset of $S$ with its labels is a nondegenerate cyclic tile
of size $m$ in $\N^d$. In the rows treated by enumeration its shape occurs,
up to a permutation of the coordinates, among the representative tiles of
the row, and where certificates are evaluated its labels and maximal
Ap\'ery target are among them (Section~\ref{sec:enumeration}).
\begin{itemize}
\item $20\le m\le24$. The pair $(m,d)$ is a row of
Table~\ref{tab:census}. If $R_0(B)\ge D(B)$, apply
Corollary~\ref{cor:shape}. Otherwise $(m,d)=(21,3)$ and the tile is the
exception, whose $96$ certificates are positive; apply
Theorem~\ref{thm:path}.
\item $25\le m\le29$ and $e\le6$. Theorem~\ref{thm:twenty} gives
$W(S)\ge20$.
\item $25\le m\le29$ and $e\ge7$, or $30\le m\le38$ and $e\ge6$. The
pair is one of the $63$ rows of Table~\ref{tab:profiles}. If $L(H(B))\ge0$,
apply Corollary~\ref{cor:profile}. Otherwise $H(B)$ is one of the four
profiles \eqref{eq:negative}, and Corollary~\ref{cor:exceptions} and
Corollary~\ref{cor:shape} give $W(S)\ge R_0(B)-D(B)>0$.
\item $30\le m\le38$ and $e=4$. By Table~\ref{tab:low} and
Theorem~\ref{thm:path}, $W(S)\ge\min\PC\ge31$.
\item $30\le m\le38$ and $e=5$. By Table~\ref{tab:low}, $R_0(B)\ge D(B)$;
apply Corollary~\ref{cor:shape}.
\end{itemize}
For $m\le29$ we have $\lfloor(m-1)/3\rfloor\le9$, and for $m\le38$ it is
at most $12$; Tables~\ref{tab:census}--\ref{tab:low} and
Table~\ref{tab:profiles} contain exactly the pairs listed. This exhausts
all cases. \qed

The only previously established cases of Wilf's conjecture used in
this proof are $m\le19$, $e\le3$ and $3e\ge m$.

\section{Computations and reproducibility}\label{sec:computations}

The supplement contains all programs, their outputs, a SHA-256 manifest
and a single verification script. The tile tables use the following
programs.
\begin{itemize}
\item[(P1)] A C program using the increasing-sequence search in degree
and lexicographically decreasing order, which locates predecessors by
residue. A derived version (P1$'$) evaluates the shape first and prints
a hash of the complete set of enumerated tiles.
\item[(P2)] A C program written separately from P1, with the same order
but with cells indexed by packed coordinates; a variant (P2$'$) widens
the packing to $m\le38$, $d\le4$.
\item[(P3)] A C program written separately from both, using degree and
lexicographically increasing order, an explicit table of the candidate
cells \eqref{eq:candidates} and bit sets. For Table~\ref{tab:ext}
it evaluates \eqref{eq:Lrec} and checks divisibility by $m$ in
Lemma~\ref{lem:exact} on every certificate. It also compares with
\eqref{eq:carry}--\eqref{eq:pc} on a regular sample and on every
exceptional tile. It uses both formulas for the exception in
Table~\ref{tab:census} and the direct definition for $d=3$ in
Table~\ref{tab:low}. It prints the tile-set hash.
\item[(P4)] The exact-cover search of Section~\ref{sec:enumeration}: a
Python version in the supplement of \cite{Collier24}, used there for
Table~\ref{tab:census}, and a JavaScript version here, used for $d=3$ in
Table~\ref{tab:low}.
\end{itemize}
For this version Table~\ref{tab:census} was recomputed by P1$'$ and P3,
Table~\ref{tab:ext} by P1, P2 and P3, and Table~\ref{tab:low} by P1$'$,
P2$'$ and P3, together with P4 for $d=3$. In every row the programs agree
on every column, and the tile-set hashes agree wherever both P1$'$ and P3 ran. The rows of
Table~\ref{tab:census} also agree with the published supplement of
\cite{Collier24}, which used P4 and a further C program; its
verification scripts were rerun on the unmodified release. The fresh rows
of Table~\ref{tab:ext} agree with the outputs archived when they were
first computed. The saved path-certificate witnesses of Tables~\ref{tab:ext}
and~\ref{tab:low} and all exceptional tiles are re-evaluated from
\eqref{eq:carry}--\eqref{eq:pc} by the verification script. These
witnesses show that the certificate minima are attained on tiles; the
lower bounds rest on the exhaustive runs.

The profile bound was computed by two independent implementations, in
Python and in JavaScript, which agree on the number of profiles, the
minimum of $L$ and the negative profiles in all $63$ rows. The Python
program also checks the growth function against explicit monomial order
ideals and checks Theorem~\ref{thm:shadow} on all $5{,}677$ nondegenerate
downsets with $d=2$ and $4\le m\le16$, $d=3$ and $5\le m\le12$,
or $d=4$ and $6\le m\le10$, and on $3{,}000$ further random downsets with $3\le d\le6$.
The checks of Section~\ref{sec:exceptions} take under a minute; the
complete tile enumeration takes about three CPU-hours on a current
processor, dominated by the rows with $d=5$ in Table~\ref{tab:ext}, $d=6$
in Table~\ref{tab:census} and $d=4$ in Table~\ref{tab:low}.

To check the archived outputs against Tables~\ref{tab:profiles}--\ref{tab:low},
run \texttt{python3 supplement/verify.py} from the extracted archive.
This recomputes all profile bounds and the exceptional-profile checks.
The supplement gives separate instructions for repeating the exhaustive
tile enumerations.

\paragraph{Computer and AI assistance.}
This is a computer-assisted proof: its finite verification uses the
computations described above. AI tools assisted with mathematical
exploration, proof development, code preparation, independent checking of
the computations, and drafting and review of the manuscript. The retained
sources and outputs make the computational evidence available for
inspection and reproduction. The author is responsible for the
mathematical claims and the submitted manuscript.

\end{document}